\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1.08in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,67,103}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\hypersetup{pdftitle={Extension and local embedding of CR structures with two positive Levi eigenvalues},pdfauthor={Xuyang Peng}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb C T}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\db}{\bar\partial_b}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cS}{\mathcal S}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\wt}{\widetilde}
\newcommand{\GL}{\operatorname{GL}}
\title{Extension and local embedding of CR structures\\ with two positive Levi eigenvalues}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A smooth formally integrable CR structure of hypersurface type extends locally to a complex structure on one side at every point with at least two positive Levi eigenvalues. The extension is smooth up to the boundary and can be made on a global collar when the condition holds for a global coorientation. We deduce local embeddability in the weakly pseudoconvex case and when there are also at least two negative eigenvalues. In particular every smooth strictly pseudoconvex CR manifold of real dimension five is locally embeddable in $\C^3$. We construct a smooth foliation by five-dimensional CR submanifolds together with simultaneous realizations of the leaves. On each approximate leaf two different exponential weights separate the estimate for the top-degree error from the estimate for a primitive. The same argument gives local parallel frames for flat CR connections in the strictly pseudoconvex five-dimensional case. We also compute the Levi form of the eleven-dimensional example of Rossi and find one eigenvalue of each sign and three zero eigenvalues.
\end{abstract}

\tableofcontents

\section{Introduction}

A CR structure of hypersurface type on a real $(2n-1)$-manifold $M$ is given by a complex subbundle $E\subset\T M$ of rank $n-1$ such that
\[
 E\cap\bar E=0,\qquad [\Gamma E,\Gamma E]\subset\Gamma E.
\]
We take $E$ to be the $(0,1)$ bundle and work in the smooth category. Write $H$ for the real hyperplane field with complexification $E+\bar E$. For a real nonvanishing annihilator $\theta$ of $H$ we use the Levi form
\[
 \mathcal L_\theta(L,\bar K)=-\ii\theta([L,\bar K]),\qquad L,K\in E .
\]
For a boundary defined by $r=0$ with interior $r<0$, the corresponding choice is $\theta=-\dd r\circ J$ on the boundary, with $J$ the complex structure. Thus a graph with positive definite real Hessian has positive Levi form on the side above the graph. We count positive and negative eigenvalues strictly, allowing the other eigenvalues to vanish.

\begin{theorem}[One-sided extension]\label{thm:side}
If $\mathcal L_\theta$ has at least two positive eigenvalues at $p$, then near $p$ the given CR structure is induced by a smooth integrable almost complex structure on a manifold with boundary. The induced form $-\dd r\circ J$ on $M$ is a positive multiple of $\theta$.

If $\theta$ is global and this hypothesis holds everywhere, the extension exists on a collar of all of $M$.
\end{theorem}

\begin{theorem}[Local embedding]\label{thm:embed}
Suppose $\mathcal L_\theta$ has at least two positive eigenvalues at $p$. Either of the following additional hypotheses suffices for a smooth local CR embedding in $\C^n$ at $p$.
\begin{enumerate}
\item $\mathcal L_\theta$ is semipositive in a neighborhood of $p$.
\item $\mathcal L_\theta$ has at least two negative eigenvalues at $p$.
\end{enumerate}
In the second case, if the coorientation is global and the two sign counts hold everywhere, $M$ embeds as a real hypersurface in a complex manifold of dimension $n$.
\end{theorem}

In particular, for $n=3$ and definite Levi form this answers Problem 12.1.1 of the \emph{Several Complex Variables Problem List} \cite{SCV}. By \cite[Theorem 1 and the subsequent remarks]{BHN} the local Poincar\'e lemma in degree $(0,1)$ then holds as well. There is a corresponding assertion for systems. In a smooth local trivialization of a complex vector bundle a flat tangential connection, in the frame convention of \cite{GW1}, has a matrix of one-forms $\omega$ on $E$ satisfying $\db\omega=\omega\wedge\omega$.

\begin{theorem}[Local frames]\label{thm:frame}
On a strictly pseudoconvex five-dimensional CR manifold, every such smooth matrix admits a smooth local solution $B$ with values in $\GL_\ell(\C)$ of
\[
 \db B=-B\omega
\]
for every bundle rank $\ell$.
\end{theorem}

\subsection*{Comparison with previous results}

The local embedding problem in the strictly pseudoconvex case was solved in real dimension at least nine by Kuranishi \cite{Ku}, and in dimension at least seven by Akahori \cite{Ak} and Webster \cite{We}. Webster constructs successive approximate hypersurfaces and solves the linearized equations on their images by integral operators. Gong and Webster \cite{GW3} constructed embeddings of every class $C^a$, $a<m+1/2$, for integer $m\ge4$ and $C^m$ structures in that dimension range. Their papers \cite{GW1,GW2} treat the analogous vector bundle problem. The introduction of \cite{GW1} singles out both five-dimensional questions, including the bundle problem over a Heisenberg ball.

There is a specific difficulty in real dimension five. On a hypersurface of $\C^3$ the tangential derivative of a one-form has top degree. In the local Henkin formula used in higher dimensions, the range $0<q<n-2$ for a homotopy without an additional term on arbitrary data no longer includes $q=1$. See Nagel and Rosay \cite{NR} and the discussion following the operator estimates in the introduction of \cite{GW2}. A cutoff gives a homotopy on compactly supported data, but introduces a new error linear in the original one. Although the derivative of the cutoff is supported away from the center, the integral operator carries this error into the interior.

Catlin \cite[Theorem 1.1, Corollary 1.2 and Theorem 1.3]{Ca} proved the corresponding extension and embedding results with three positive eigenvalues and, for the two-sided conclusion, three eigenvalues of each sign. His extension proof solves a deformation problem with mixed boundary conditions. Cho \cite{Cho} treats pseudoconvex structures of finite type with one degenerate eigenvalue in real dimension at least seven. For finite $1$-type and comparable Levi eigenvalues, Cho \cite{Cho2} obtains a concave-side extension from real dimension three and a convex-side extension from real dimension seven. Theorems \ref{thm:side} and \ref{thm:embed} allow arbitrary nullity subject to the indicated sign counts, including varying rank. We use Catlin's boundary coordinate, matching and comparison results \cite{CaNN,Ca} after constructing the local extensions.

The sign counts in \cref{thm:embed} are sharp as uniform sufficient conditions. Take a nonrealizable strictly pseudoconvex three-dimensional germ \cite{JT} times a complex ball. A generic realization of the product would restrict to CR functions on the germ whose differentials span the annihilator of its CR line. Selecting two independent differentials would give a realization. The indefinite examples in \cite{JT,JT2} have just one eigenvalue of one sign. The claim of a nonrealizable $2$-concave hypersurface in \cite[end of \S2]{BHN} and the discussion in \cite[p.~468]{Ca} require particular attention. In \cite[Example 3]{Ro} Rossi reports two positive and two negative eigenvalues and one zero. We give a direct calculation in Section~\ref{sec:rossi}. It uses only the fields of that example and is independent of our embedding argument.

\subsection*{Outline of the proof}

We use the two positive directions to build a foliation by strictly pseudoconvex five-dimensional submanifolds. When $n=3$ the entire patch is a single leaf. Constructing these leaves is itself a nonlinear CR problem. We vary their position, their realizations and a frame of the ambient CR annihilator at the same time. The frame turns the compatibility equation for the realization error $f$ into $D f=c\wedge f$, where $D$ is the tangential differential on the approximate leaf. The frame error $c$ in turn has derivative quadratic in $c$ up to a term linear in $f$. We arrange twice the exponential decay for $f$ as for $c$.

On a convex graph let $v$ be the imaginary part of the last complex coordinate. An error of size $\exp(-L(R-v))$ can be multiplied by a CR function of modulus $\exp(bL(R-v))$ with $b>1$. Apply the top-degree operator only to the derivative of the weighted, cut-off error and divide back. The large multiplier now acts on a quadratic term in the interior and on a linear term only in a thin outer shell. The difference between the original cut-off error and this remainder is closed. We solve for its primitive with a second exponent $aL$, $a<1$. The small loss in this last exponent is paid for by the spatial gain of the scalar solution operator and variable-scale smoothing. In particular the remainder involves the derivative of the cutoff times the original data. It is not an operator on the top-degree derivative alone.

The construction gives joint smoothness in the leaf and parameter variables. The leaf parameters are real and need not be CR functions. We fill the leaves on their convex sides and extend the coefficients of the remaining fields as holomorphic functions on the filled leaves. Uniqueness on the leaves then supplies the remaining bracket equations.

\section{The slice equations}\label{sec:slice}

\begin{theorem}[Simultaneous realization of slices]\label{thm:slice}
Under the local hypothesis of \cref{thm:side}, there are product coordinates $(x,y)$ near $p$ with $x\in\R^5$, $y\in\R^{2n-6}$, and a smooth map $F(x,y)\in\C^3$ such that each plaque $y=\mathrm{constant}$ is a CR submanifold of CR dimension two. The map $F(\cdot,y)$ realizes it as a strictly convex graph. The induced coorientation is positive on the plaques.
\end{theorem}

We first describe the unknowns and the algebra of a single correction. The analysis of the correction occupies Sections \ref{sec:kernel}--\ref{sec:iteration}.

\subsection{The initial approximation}

Write the ambient coordinates as $(z,t,w)$, $z\in\C^2$, $t\in\R$ and $w\in\C^{n-3}$. We can make the annihilator of $E$ as close as desired, in any prescribed finite smooth norm on a fixed box, to the span of the column
\begin{equation}\label{eq:pi0}
 \pi_0=\big(\dd z_1,\dd z_2,\dd(t+\ii|z|^2+\ii H_0(w)),\dd w\big)^{\mathsf t},
\end{equation}
where $H_0$ is a Hermitian form. Here and below a block of coordinates in a column is expanded into its individual entries.

For this normalization put $\xi=(z,w)$. Start with the bundle equal to the span of $\partial_{\bar\xi_j}$ at the origin, and normalize the frame by its values on $\bar\xi$. The frame commutes, since every bracket belongs to $E$ and kills all $\bar\xi_j$. The horizontal linear terms in its $t$-coefficients have the form $A\xi+B\bar\xi$, with $B$ symmetric by commutation at zero. Adding a real quadratic polynomial to $t$ cancels the symmetric antiholomorphic part and the Hermitian part of $A$ by taking a real part of an antiholomorphic quadratic and a Hermitian quadratic, respectively. The remaining matrix is $-\ii$ times a Hermitian matrix representing the Levi form up to a positive factor, with $\theta(\partial_t)>0$. Split off a positive two-plane and take its Levi-orthogonal complement. A linear change of complex coordinates gives the quadratic in \eqref{eq:pi0}. Under $(\xi,t)\mapsto(\delta\xi,\delta^2t)$ pull back the fields and multiply by $\delta$. The remaining terms tend to zero in every fixed smooth norm by Taylor's formula. This is the normalization used in \cite[\S1]{GW3}, allowing an indefinite or singular complementary block.

Project $\pi_0$ onto the annihilator of the rescaled $E$ along the span of $\dd\bar\xi$ and denote the resulting column by $\pi$. There is a smooth matrix of one-forms $\Omega$, tending to zero under dilation, such that
\begin{equation}\label{eq:structure}
 \dd\pi=\Omega\wedge\pi,\qquad
 \dd\Omega-\Omega\wedge\Omega=0\pmod{\pi}.
\end{equation}
Indeed the $\dd\bar\xi\wedge\dd\bar\xi$ terms vanish by involutivity. Assign each remaining term in $\dd\pi$ to one of its $\pi$ factors in the coframe $(\pi,\dd\bar\xi)$. The coefficients tend to zero since $\dd\pi_0=0$. Differentiating once more and comparing the terms with exactly one $\pi$ factor proves the second assertion entrywise.

Put $x=(z,t)$ and use $y\in\C^{n-3}$ as real parameters. The unknowns are
\[
 G(x,y)=(x,W(x,y)),\qquad F(x,y)\in\C^3,\qquad B(x,y)\in\GL_n(\C).
\]
Initially $W=y$, $B=I$ and
\begin{equation}\label{eq:f0}
 F_0=(z,\zeta+\ii\zeta^2),\qquad \zeta=t+\ii|z|^2 .
\end{equation}
This graph projects diffeomorphically onto its first two complex coordinates and the real part of its last coordinate. Its height is $|z|^2+t^2-|z|^4$, with positive definite Hessian also in the projected coordinates near zero. The components of $F_0$ are killed by $\partial_{\bar z_j}-\ii z_j\partial_t$.

Fix a small ball in $x$, a parameter ball and a number $R_0>0$. We work in a small fixed $C^6_x$ neighborhood of the initial maps, uniformly in $y$. We choose the balls first and then $R_0$ so that in this neighborhood every $F$ has the following properties. Its graph has a common projected coordinate ball on which its height has Hessian bounded below by a fixed positive constant. All points with $\im F_3\le 2R_0$ lie in the interior of this part of the graph with a uniform margin. These properties follow from the strict minimum in \eqref{eq:f0} and stability of the projection. We may decrease the neighborhood after fixing $R_0$.

\subsection{Two coupled residuals}

All exterior derivatives on a plaque are taken with $y$ fixed. The five complex covectors $(\dd_x F,\dd_x\bar z)$ form a coframe with commuting dual fields $(T_1,T_2,T_3,Y_1,Y_2)$. In particular, $Y_i F=0$ and $Y_i\bar z_j=\delta_{ij}$. The $Y_i$ are the pulled-back antiholomorphic fields of the graph of $F$. We use $D$ for their exterior differential, identifying forms by their components on this frame. Thus $(D h)_{12}=Y_1h_2-Y_2h_1$. The use of the fixed functions $\bar z$ in the normalization will be helpful in varying $F$.

Let $\Pi=G^*\pi$, $\omega=G^*\Omega$ along the plaque. Define a column $f$ and a matrix $c$ of tangential one-forms by
\begin{equation}\label{eq:errors}
 f_i=B\Pi(Y_i),\qquad c_i=(Y_i B+B\omega(Y_i))B^{-1}.
\end{equation}
At the initial maps they tend to zero in every fixed joint norm as $\delta\to0$. The pullback of \eqref{eq:structure} gives
\begin{equation}\label{eq:compat}
 D f=c\wedge f,\qquad
 D c=c\wedge c+B\big(G^*(\dd\Omega-\Omega\wedge\Omega)\big)|_Y B^{-1}.
\end{equation}
For the second equation one can differentiate $cB=DB+B\omega|_Y$ and use $D^2=0$. The last term is linear in $f$ with coefficients smooth in the maps and their first $x$ derivatives. We shall call $c$ the frame error and $f$ the slice error. It is enough to obtain $f=0$ with $B$ invertible, since this means $G_*Y_i\in E$. The purpose of the frame equation is to control $D f$.

\subsection{Linearization}

For variations $(\dot W,\dot F)$ write $V=(0,\dot W)$ for the real variation of $G$. Define pointwise real-linear maps
\begin{equation}\label{eq:H}
 H_1\dot B=\dot B B^{-1},\qquad
 H_2(\dot W,\dot F)=B h,\qquad
 h=\pi(V)-\sum_{\nu=1}^3\Pi(T_\nu)\dot F_\nu .
\end{equation}
They are uniformly invertible. Indeed at the model the $\dd w$ rows in $H_2$ recover $\dot W$, and the remaining block on $\dot F$ is triangular with last diagonal entry $-(1+2\ii\zeta)^{-1}$.

\begin{lemma}\label[lemma]{lem:linear}
At fixed $B$ the first variation of $f$ is
\begin{align}
 \dot f_i={}&Y_i(Bh)-c_i Bh+B\Omega(V)\Pi(Y_i)\notag\\
 &+B\sum_\nu\dot F_\nu\big\{T_\nu(\Pi(Y_i))-
                             \omega(T_\nu)\Pi(Y_i)\big\}.\label{eq:variation}
\end{align}
At fixed $(W,F)$ the variations of $c,f$ are $D(H_1\dot B)+[H_1\dot B,c]$ and $(H_1\dot B)f$, respectively.
\end{lemma}
\begin{proof}
Differentiating the normalization of $Y_i$ gives
$\dot Y_i=-\sum_\nu(Y_i\dot F_\nu)T_\nu$.
The variation of the pulled-back form at fixed $Y_i$ is
$Y_i(\pi(V))+\dd\pi(V,G_*Y_i)$.
Using \eqref{eq:structure} and the definition of $h$ we get
\begin{align*}
 B^{-1}\dot f_i
  &=Y_i h-\omega(Y_i)h+\Omega(V)\Pi(Y_i)\\
  &\quad +\sum_\nu \dot F_\nu
       \big\{Y_i(\Pi(T_\nu))-\omega(Y_i)\Pi(T_\nu)\big\}.
\end{align*}
Now apply
\[
 Y_i(\Pi(T_\nu))=T_\nu(\Pi(Y_i))
 +\omega(Y_i)\Pi(T_\nu)-\omega(T_\nu)\Pi(Y_i),
\]
which follows from $[Y_i,T_\nu]=0$. Multiplying by $B$ gives \eqref{eq:variation}. The two remaining formulas follow by differentiating \eqref{eq:errors}.
\end{proof}

Thus we solve $D(H_1\dot B)=-c$ and $D(H_2(\dot W,\dot F))=-f$ up to errors. In the first equation we can afford the entire cost of a slice variation because $f$ is assigned the faster decay. In the second, even the term with a derivative of the old error is multiplied by a slice variation.

\section{Integral operators in complex dimension three}\label{sec:kernel}

We need two forms of the tangential homotopy. The first is for compactly supported data of degree one. The second solves for closed one-forms on an inner sublevel. We derive both from the double-support kernels in Henkin's formula, cf.\ \cite[\S3 and Appendix B]{GW2}. We include the computation at the diagonal and the dependence on moving graphs.

\subsection{Compactly supported data}

In this section write $Z$ for the output point, $\zeta$ for the integration point on a strictly convex graph $S\subset\C^3$, and $r$ for its height function minus the last imaginary coordinate. We use boundary orientation for $r<0$. With complex gradients and bilinear pairings put
\[
 d=\zeta-Z,\quad p=\partial r(\zeta),\quad q=\partial r(Z),
 \quad A=p\cdot d,\quad B=q\cdot d.
\]
Here $B$ is a scalar denominator, used only in this section. On the common graph patch,
\begin{equation}\label{eq:conv}
 \re A,\ -\re B\ \ge c_0|d|^2
\end{equation}
by Taylor's formula in the projected coordinates and the bounded slope. For $U$ and $V$ antiholomorphic tangent vectors at $\zeta$ and $Z$ let $p_U=Up$, $q_V=Vq$ and define
\[
 J(U)=\frac{\det(p,q,p_U)}{A^2B},\qquad
 K(V)=\frac{\det(p,q,q_V)}{AB^2}.
\]
Writing $\dd\zeta=\dd\zeta_1\wedge\dd\zeta_2\wedge\dd\zeta_3$ and $\kappa_0=(8\pi^3\ii)^{-1}$, set
\begin{equation}\label{eq:PQ}
 P h=\kappa_0\int_S\dd\zeta\wedge J\wedge h,\qquad
 (Q k)(V)=\kappa_0\int_S K(V)\,\dd\zeta\wedge k .
\end{equation}
The inputs have degrees one and two. The wedge with $\dd\zeta$ makes the formulas independent of extensions of tangential forms to ordinary forms.

\begin{lemma}\label[lemma]{lem:compact}
The kernels are locally integrable. For smooth compactly supported one-forms on the graph,
\begin{equation}\label{eq:compact}
 D P h+Q D h=h .
\end{equation}
\end{lemma}
\begin{proof}
Write $A_\eta=A+\eta$, $B_\eta=B-\eta$ for $\eta>0$ and use subscripts $\eta$ for the corresponding regularizations. Put
\[
 \Delta=(|d|^4+|\im B|^2)^{1/4}.
\]
Both regularized denominators dominate a constant times $\eta+\Delta^2$ by \eqref{eq:conv} and $|A-B|\le C|d|^2$. For fixed $Z$ the region $\Delta<s$ has measure $O(s^6)$, since the imaginary pairing is one real coordinate with nonzero differential at $Z$ and the other four coordinates are $O(s)$. Since $p\wedge q=O(|d|)$, on each dyadic annulus $\Delta\asymp s$ the kernels have size $O(s^{-5})$ and mass $O(s)$. This proves local integrability and convergence of the regularized operators on smooth data.

In separate variables we have
\begin{equation}\label{eq:jump}
 V(J_\eta(U))-U(K_\eta(V))
 =\frac{\eta\det(p+q,p_U,q_V)}{A_\eta^2B_\eta^2}.
\end{equation}
In fact the numerator on the left is
\[
 -B_\eta\det(p,p_U,q_V)+A_\eta\det(q,p_U,q_V)
 -(q_V\cdot d)\det(p,q,p_U)+(p_U\cdot d)\det(p,q,q_V).
\]
The terms independent of $\eta$ cancel by alternation of four columns in dimension three. Stokes' theorem, using compact support, moves the $U$ derivative in \eqref{eq:jump} onto $h$ with a minus sign. Hence the right hand side wedged with $h$ and preceded by $\kappa_0\dd\zeta$ computes $(D P_\eta h+Q_\eta D h)(V)$.

Translate $Z$ to zero, use unitary coordinates and scale the defining function by a positive constant to make $q=(0,0,1)$. The scaling only changes the regularization parameter. Write $\zeta=(w,x+\ii t)$ with $w\in\C^2$. The expansion is
\[
 r=2x+H(w)+\re T(w)+O(|x+\ii t|\,|\zeta|+|\zeta|^3),
\]
where $H$ is positive Hermitian and $T$ holomorphic quadratic. Real convexity along the tangent plane gives $|T(w)|<H(w)$ for $w\ne0$ by rotating $w$. With $w=\sqrt\eta\,u$ and $t=\eta\tau$ the limits of $A_\eta/\eta$ and $B_\eta/\eta$ are
\[
 m_0+\ii(\tau+\im T(u)),\quad -m_0+\ii\tau,\qquad
 m_0=1+\tfrac12(H(u)+\re T(u)).
\]
At zero $\det(p+q,p_U,q_V)$, as a form in $U$, wedged with $h$ has coefficient $2\det(H)h(V)$ on $\dd\bar w_1\wedge\dd\bar w_2$. Wedging on the left with $\dd\zeta$ gives the further factor $4\ii$ in oriented Lebesgue measure. The volume scaling $\eta^3$ cancels the remaining power of $\eta$. The integral in $\tau$ of the reciprocal of the squared product of the two limits is
\[
 \frac{\pi}{2}\big(1+(H(u)+T(u))/2\big)^{-3}
\]
by the double pole in the upper half-plane. Circle averaging in $u$ eliminates $T$ by the binomial series. The remaining integral of $(1+H(u)/2)^{-3}$ over $\C^2$ is $2\pi^2/\det H$. The coefficient before normalization is therefore $8\pi^3\ii$. These limits use the integrable majorant $C(1+|u|^2+|\tau|)^{-4}$ from the denominator bounds, since $\im B=t$ in this chart. Away from zero the right side of \eqref{eq:jump} tends to zero. This gives the identity in distributions, with the smoothness of the outputs also following from \cref{lem:jets} below.
\end{proof}

\subsection{Closed data and the separated shell}\label{sec:closed}

Let $v=\im Z_3$ and suppose the graph sublevel $v\le\rho$ is compactly contained in the patch. For a small $\theta_0>0$ choose a cutoff $\chi(v)$ equal to one up to $\rho-2\theta_0$ and zero from $\rho-\theta_0$ on, with derivatives of order $l$ bounded by $C_l\theta_0^{-l}$.

\begin{lemma}\label[lemma]{lem:closed}
If $D h=0$ on $v<\rho$, then on $v<\rho-5\theta_0/2$ there is a solution $P_{\rm cl}h$ of $D P_{\rm cl}h=h$. It is the sum of $P(\chi h)$ and an integral against $D\chi\wedge h$ with a smooth kernel separated from the diagonal.
\end{lemma}
\begin{proof}
By \eqref{eq:compact} it suffices to find a primitive for $Q(D\chi\wedge h)$. On the shell define
\[
 \alpha=\frac{p}{A},\qquad \beta=\frac{q}{B},\qquad
 \gamma=\frac{e_3}{\zeta_3-Z_3}.
\]
All three columns pair to one with $d$. Since $V\beta$ pairs to zero, expanding the determinant of $\alpha-\gamma,\beta-\gamma,V\beta$ yields
\begin{equation}\label{eq:shell}
 K(V)=\det(\alpha,\beta,V\beta)
 = V\det(\alpha,\gamma,\beta)+\det(\gamma,\beta,V\beta).
\end{equation}
Here $V\gamma=V\alpha=0$. The second term has numerator $\det(e_3,q,q_V)$ and denominator $(\zeta_3-Z_3)B^2$.

Every holomorphic polynomial in $\zeta$ integrates to zero against $\dd\zeta\wedge D\chi\wedge h$ by Stokes, since $D\chi\wedge h=D(\chi h)$. On the shell $\im(\zeta_3-Z_3)\ge\theta_0/2$ and $\re B\le-c_0|d|^2$. Each reciprocal can be uniformly approximated there by polynomials in $\zeta$ by geometric expansion about a point sufficiently far along the positive imaginary or negative real axis, respectively. Thus the second term in \eqref{eq:shell} integrates to zero. The desired solution is
\[
 P_{\rm cl}h=P(\chi h)+\kappa_0
 \int_S\det(\alpha,\gamma,\beta)\,\dd\zeta\wedge D\chi\wedge h .
\]
All derivatives of the additional kernel in its point and gradient arguments are bounded by polynomials in $\theta_0^{-1}$ by separation and \eqref{eq:conv}.
\end{proof}

\subsection{Estimates on a moving family}\label{sec:jets}

Write $\partial^\nu$ for a joint derivative in the original spatial and parameter coordinates. For a map $a(x,y)$ write $|a|_{[k]}$ for the pointwise maximum over all partial derivatives of total order at most $k$ in $(x,y)$. Use
\[
 \|a\|_k=\sup |a|_{[k]},\qquad
 \|F\|_{k;l}=\max_{0\le j\le l}\|\nabla_x^j F\|_k .
\]
The notation $\|a\|_{k;1/2,x}$ below means the maximum of the spatial $C^{1/2}$ norms of these joint derivatives, uniformly in the parameters. We pull the operators back by $F$, using fixed $x$ coordinates and the coframe dual to the $Y_i$ on the graph.

\begin{lemma}\label[lemma]{lem:jets}
Work on the graph patches of Section~\ref{sec:slice}, with $\|F\|_{1;6}$ bounded and with the indicated uniform geometry. For smooth data supported inside the common patch,
\begin{equation}\label{eq:op}
 \|P h\|_{k;1/2,x}\le C_k\,\mathcal N_k(h),\qquad
 \|Q h\|_k\le C_k\,\mathcal N_k(h),
\end{equation}
where the inputs in the two inequalities have the appropriate degrees. For $k=0,1$ put $\mathcal N_k(h)=\|h\|_k$. For $k\ge2$ put
\[
 \mathcal N_k(h)=\|h\|_k+(1+\|F\|_{k;6})\|h\|_{k-1}.
\]
In this case $C_k$ can depend on $\|F\|_{k-1;6}$. For $P_{\rm cl}$ on the inner region of \cref{lem:closed}, the first estimate holds locally in $x$ on balls in that region, with an additional polynomial factor in $1+\theta_0^{-1}$ and the input norms taken up to the support of $\chi$.
\end{lemma}

\begin{proof}
At fixed input and output coordinates, a parameter derivative of a support denominator can vanish to only first order at the diagonal. We differentiate in coordinates which preserve its imaginary part.

Use $x'$ for the integration variable, so $\zeta=F(x',y)$, $Z=F(x,y)$. All smooth form factors and the pullbacks of $p,q$ and their tangential derivatives are smooth algebraic expressions in the first two spatial derivatives of $F$ at the respective points, with bounded inverses. This follows by differentiating the projection to the graph coordinates. Localize smoothly to a fixed neighborhood of the diagonal. There use
\begin{equation}\label{eq:move}
 h'=(x'-x)_{1,\ldots,4},\qquad
 \tau=\im\big(q\cdot(F(x',y)-F(x,y))\big)
\end{equation}
as integration coordinates, permuting real coordinates if needed. The derivative with respect to the omitted component of $x'$ is separated from zero by the complex normal and transversality. Uniform charts suffice, by shrinking the original box around the initial model. Decompose into smooth dyadic pieces with $\Delta\asymp s$, using cutoffs in $\Delta^4/s^4$.

We record the size bounds after any $k$ joint derivatives at fixed $(h',\tau)$, first suppressing constants depending on the jets. On the annulus $|h'|\le Cs$, $|\tau|\le Cs^2$.
\begin{itemize}
\item The implicit input $x'$ has bounded derivatives, and all derivatives of $x'-x$ are $O(s)$. Indeed $x'-x=0$ at $(h',\tau)=0$ identically in $(x,y)$, so apply the mean value formula in $(h',\tau)$ after implicit differentiation. The Jacobian and its derivatives are bounded.
\item By the segment formula the same $O(s)$ bound holds for $d$ and $p-q$. The real part of $q\cdot d$ is $O(s^2)$ with all these derivatives. To see this, expand $F$ on the segment from $x$ to $x'$ and use $\re(q\cdot F_x)=0$ identically. The imaginary part is fixed. Adding $(p-q)\cdot d$ gives the same bound for $A$. Thus the inverses of $A,B$ cost $O(s^{-2})$ each even after differentiation. The annular cutoff has bounded derivatives.
\end{itemize}
It follows that the differentiated integrand has size $O(s^{-5})$ times data derivatives through $k$, on a set of volume $O(s^6)$, giving summable bounds.

For the additional spatial modulus of $P$, return to $x'$ after differentiating each annulus. We have a sum of kernels acting on joint derivatives of the data at $(x',y)$. Each coefficient has the preceding $O(s^{-5})$ bound. One further spatial output derivative at fixed $x',y$ gives $O(s^{-7})$. Here are details of the change of differentiation. Each moving derivative of $x'$ and of the Jacobian, expressed back in the original variables by implicit differentiation of \eqref{eq:move}, has bounded first output derivative. The differentiated $p-q$ and support denominators then have bounded first output derivatives by their original expressions. This costs at most $O(s^{-2})$ relative to the size bounds above. For the cutoff, moving derivatives of $|d|^4+\tau^2$ have size $O(s^4)$ and one fixed-input derivative of those expressions has size $O(s^2)$, since $\tau$ was fixed in the moving differentiation. No derivative hits the data. For separation $l$ of the two outputs, integrate along the segment between them or use the size bound. This gives $C\min(s,l/s)$ in integral norm, which sums to $C\sqrt l$.

For precision, all constants in these estimates obey the dependence stated in the lemma. Before taking joint derivatives, one needs at most two spatial derivatives of $F$ in the forms or the segment remainders. Implicit derivatives are obtained by solving with the same nonzero partial derivative in \eqref{eq:move}. The mean value estimate in the integration coordinates and the final fixed-input derivative require at most two more spatial derivatives. To check linear dependence on the highest norm, first differentiate a composition $a(x'(x,y),y)$. A term with a derivative of $a$ of order $k$ has only first derivatives of its inner map. A $k$th derivative of the inner map occurs only with a first derivative of $a$. All intermediate orders are at most $k-1$. The same induction applies to the implicit equation after isolating the term linear in the highest derivative of $x'$. Products split the joint derivatives between their factors. The extra spatial differentiations in the geometry estimates may be taken on the resulting expressions and fit within the six extra orders; the data are never differentiated in the mean value estimates for the geometry. Thus for $k\ge2$ at most one factor needs the top joint norm, and if that factor is geometric the data have order at most $k-1$. For $k=1$ the fixed geometric bound suffices. Off the diagonal the estimates follow by direct differentiation. The shell correction in \cref{lem:closed} has the same dependence by separation, with powers of $1+\theta_0^{-1}$ from cutoff derivatives and denominators. This proves \eqref{eq:op} and smoothness by convergence of the differentiated series.
\end{proof}

\section{Two weights and a moving sublevel}\label{sec:weights}

The maps will always be defined on the original product box. Only the region on which we require a small residual changes. We write $h_1=c$, $h_2=f$ and denote the triple $(B,W,F)$ by $U$. Thus the subscripts $d=1,2$ on $h_d$ specify decay rates; both are one-forms.

\subsection{Parameters and inductive quantities}

Fix
\begin{equation}\label{eq:constants}
 \eps=10^{-4},\quad b=1+\eps,\quad a=1-2\eps,\quad
 \lambda=2\cdot 10^{-3},\qquad K_*=10^8 .
\end{equation}
The large integer is only used to make one Taylor remainder small. Take $s_0=R_0/1000$. For current values $L,s,R$ let the next values be
\begin{equation}\label{eq:schedule}
 L^+=bL,\qquad s^+=(1-\eps/10)s,\qquad R^+=R-6\eps s .
\end{equation}
In particular $R_\infty=0.94R_0$ and $Ls$ grows geometrically. At the current graph set
\begin{align}
 v&=\im F_3,\quad \rho=R-s,\quad \theta_0=\eps s,\quad
 \mathcal U=\{v\le\rho\},\notag\\
 A&=L(R-v),\qquad J=A+32Ls .\label{eq:depth}
\end{align}
Thus $A\ge Ls$ and $A\le J\le33A$ on $\mathcal U$. The extra summand in $J$ will ensure growth of the logarithm of the inverse smoothing length even near the receding boundary.

For the low order induction require
\begin{equation}\label{eq:low}
 \|U-U_0\|_{1;6}\le\eta_*,\qquad
 |h_d|_{[1]}\le e^{-dA}\quad\text{on }\mathcal U,\qquad d=1,2 ,
\end{equation}
where $\eta_*>0$ is sufficiently small for all the geometric and invertibility conditions already specified. We can make it smaller still to keep a fixed product neighborhood in all the sublevels. We take maxima of components in fixed frames. First $L_0$ will be chosen large and then the initial dilation small. Indeed all ambient coefficient norms of any fixed finite order are uniformly bounded for small dilations, and the initial errors tend to zero.

We give the estimates for higher orders at the same time. For $k\ge2$ let $M_{j,k}$ be one plus the maximum through step $j$ of
\begin{equation}\label{eq:highnorm}
 \|U_i-U_0\|_{k;6},\qquad
 \sup_{\mathcal U_i}e^{d A_i}|h_{d,i}|_{[k]}\quad (i\le j,\ d=1,2).
\end{equation}
For the estimates of order $k$ suppose the corresponding quantities through order $k-1$ are bounded independently of $j$. We put $M=M_{j,k}$, taking $M=1$ in estimates at order $k=1$ under \eqref{eq:low}. Below $\cP_k$ denotes a changing polynomial bound in $1+L+s^{-1}+j$, depending on fixed lower norms, the initial geometry and the finitely many ambient derivatives needed at order $k$. For $k=1$ a single large $L_0$ absorbs each such factor by $e^{\gamma Ls}$ for any of the finitely many fixed positive margins $\gamma$ below. Indeed its logarithm grows at most linearly in $j$ plus $O(\log L_0)$, while $L_js_j=L_0s_0[b(1-\eps/10)]^j$. Higher orders will use eventual absorption, with this same $L_0$.

In the estimates below a factor $M$ always occurs linearly. When applying a bound with this factor to a product we use the lower order bounds on all factors other than the one carrying $k$ joint derivatives. In particular, the weight estimates below at orders $<k$ hold with no $M$ factor.

\subsection{Separating the error from its primitive}

For $\mu$ real use the nonvanishing CR function on the graph
\[
 g_\mu(Z)=\exp\{\mu L(R+\ii Z_3)\},\qquad |g_\mu(F)|=e^{\mu A}.
\]
Use the cutoff $\chi$ of \cref{lem:closed}. Define
\begin{equation}\label{eq:two}
 r_d=g_{db}^{-1}Q D(g_{db}\chi h_d),\qquad
 u_d=g_{da}^{-1}P_{\rm cl}\big(g_{da}(\chi h_d-r_d)\big).
\end{equation}

\begin{lemma}\label[lemma]{lem:weights}
On $v\le\rho$ one has
\begin{equation}\label{eq:r}
 |r_d|_{[k]}\le\cP_k M\exp(-dbA+1.1d\eps Ls).
\end{equation}
On $v<\rho-5\theta_0/2$ one has $D u_d=h_d-r_d$. Put $V_d=-H_d^{-1}u_d$. For fixed $y$ let $B_x$ be a spatial ball of radius $10L^{-2}$ centered at $x$ and contained in this inner region. On $B_x$, uniformly in $y$,
\begin{equation}\label{eq:u}
 \max_{|\nu|\le k}
 \big(\|\partial^\nu u_d\|_{C_x^{1/2}}+\|\partial^\nu V_d\|_{C_x^{1/2}}\big)
 \le\cP_k M e^{-daA(x,y)} .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:compat} we have
$|D h_d|_{[k]}\le \cP_k M e^{-(d+1)A}$.
For $d=1$ this uses the extra order of decay of $f$ in the curvature term. Thus
\[
 D(g_{db}\chi h_d)=g_{db}(\chi D h_d+D\chi\wedge h_d)
\]
has joint norm at most $\cP_k M\exp(1.1d\eps Ls)$. Indeed $db<d+1$ and on the support of $D\chi$ we have $A\le L(s+2\theta_0)$. Derivatives on a multiplier cost polynomial factors with the same exponential, by the chain rule and \eqref{eq:highnorm}. Applying \cref{lem:jets} to $Q$ and dividing proves \eqref{eq:r}.

The compactly supported identity gives
\[
 \chi h_d-r_d=g_{db}^{-1}D P(g_{db}\chi h_d).
\]
This is closed. On the whole sublevel,
\[
 |g_{da}r_d|_{[k]}\le \cP_k M
  \exp\big(-d(b-a)A+1.1d\eps Ls\big)\le\cP_k M
\]
since $b-a=3\eps$. Also $|g_{da}\chi h_d|_{[k]}\le\cP_k M$. This time \cref{lem:jets} for $P_{\rm cl}$ applies with no exponential cost. Division by $g_{da}$ and multiplication by $H_d^{-1}$ give \eqref{eq:u}, using that $A$ varies by $O(1)$ on the indicated balls and one extra spatial derivative of the multipliers suffices there. The equation follows from \cref{lem:closed}.
\end{proof}

It is essential here that only the remainder is computed with exponent $db$. Estimating the primitive directly with that exponent would introduce the large factor $\exp(d(b-1)A)$ from the interior of the patch.

\section{Convergence on a common product neighborhood}\label{sec:iteration}

\subsection{The update}

Fix a real smooth convolution kernel $\kappa$ supported in the unit ball of $\R^5$, of integral one and with all moments of orders $1$ through $K_*$ zero. One can take a linear combination of $K_*+1$ distinct dilates of a smooth bump of integral one, using polynomial interpolation at zero in the dilation variable. Write $S_t$ for convolution with $t^{-5}\kappa(\cdot/t)$. Use a bounded overlap partition $\eta_\nu(x)$ subordinate to balls of radius $L^{-2}$ centered at lattice points $x_\nu$, with derivatives of order $l$ bounded by $C_l L^{2l}$. It can be obtained by rescaling a fixed partition. Retain centers in the chart, and multiply $\eta_\nu$ by a smooth cutoff in $v(x_\nu,y)$ equal to one up to $\rho-3\theta_0$ and zero from $\rho-11\theta_0/4$ on. Denote the resulting functions by $\psi_\nu$. Define
\begin{equation}\label{eq:smoothing}
 t_\nu=e^{-\lambda J(x_\nu,y)},\qquad
 \cS V=\sum_\nu\psi_\nu S_{t_\nu}V,\qquad
 \dot U_1=\cS V_1,\qquad \dot U_2=\cS V_2 .
\end{equation}
Only convolutions at active centers are used. Update
\[
 B^+=B+\dot U_1,\qquad (W^+,F^+)=(W,F)+\dot U_2 .
\]
The algebraic inverses $H_d^{-1}$ in $V_d$ are inside the convolution because $H_2$ uses derivatives of the old maps.

For large $L_0$, $L^{-2}\ll\theta_0$ and the active $t_\nu$ are much smaller than $L^{-2}$ at all steps. This follows from the schedule, $J\ge33Ls$ at those centers, and the fixed gradient bound for $v$. Thus the active balls, enlarged to ten times their radii, lie where \cref{lem:weights} applies. The partition is full for $v\le\rho-4\theta_0$. All updates vanish outside $\mathcal U$, and are smooth in $(x,y)$ since each summand vanishes with a margin before its defining formulas cease to apply. The lattice is fixed during a step. Thus spatial differentiation at the output never differentiates an individual length $t_\nu$.

\begin{lemma}\label[lemma]{lem:inc}
For $0\le l\le K_*+1$ on $\mathcal U$,
\begin{equation}\label{eq:inc}
 |\nabla_x^l\dot U_d|_{[k]}\le\cP_k M\exp(-daA+l\lambda J).
\end{equation}
At low order the displacements in $\|\cdot\|_{1;6}$ are summably small, as small as desired by increasing $L_0$. On $\mathcal U^+=\{\im F_3^+\le\rho^+\}$ one has
\begin{equation}\label{eq:nest}
 v\le\rho-5\theta_0,\qquad
 A^+\le bA-5\eps Ls,\qquad J^+\ge (1+\eps/2)J .
\end{equation}
\end{lemma}
\begin{proof}
In the $k$ joint derivatives commute spatial derivatives onto the data or partition. Parameter derivatives can also differentiate $\log t_\nu$. Derivatives in the logarithmic scale of a convolution give rescaled smooth kernels of bounded integral norm, with integral zero for positive order. The derivatives of the logarithms and the cutoff factors cost polynomials, with $M$ allowed once at top order. Place only the $l$ extra derivatives on kernels or partition. On each mesh ball $A,J$ vary by $O(1)$, so \eqref{eq:u} proves \eqref{eq:inc}.

For $l\le6$ we have $a-33l\lambda>0.60$. This gives the summability statement and $|\im(F_3^+-F_3)|\le\theta_0/10$. Since $\rho-\rho^+=5.9\theta_0$, it gives the first inclusion in \eqref{eq:nest}. The depth $R-v$ decreases by at least $5.9\theta_0$ and at most $6.1\theta_0$. Thus $A^+\le bA-5\eps Ls$ and
\[
 J^+\ge b(J-9.3\eps Ls)\ge(1+\eps/2)J ,
\]
using $J\ge33Ls$. This last estimate explains the shift in \eqref{eq:depth}.
\end{proof}

The preceding lemma is used inductively: the current increment uses only the current smallness assumptions. The estimates involving the new sublevel follow once that increment has been made.

\subsection{High spatial derivatives of the old errors}

\begin{lemma}\label[lemma]{lem:old}
At step $j$ on $\mathcal U^+$,
\begin{equation}\label{eq:old}
 |(I-\cS)h_d|_{[k]}\le\cP_k M e^{-4J}.
\end{equation}
\end{lemma}
\begin{proof}
Let $\tau=(1+\eps/2)^{-1}$. At a point of $\mathcal U_j$ all previous sublevels contain the point and $J_i\le\tau J_j$ for $i<j$. Sum \eqref{eq:inc} for those steps, using $M_{i,k}\le M_{j,k}$ and $a A_i\ge\lambda J_i$. This last inequality pays for one spatial derivative, giving
\[
 |\nabla_x^l (U_j,\nabla_x U_j)|_{[k]}
   \le\cP_k M e^{l\lambda\tau J_j},\qquad 0\le l\le K_* .
\]
The initial functions have bounded derivatives. The same inequality holds with $h_d$ on the left: in the smooth formulas \eqref{eq:errors} the extra spatial derivatives distributed among all factors total at most $l$, and the $k$ joint derivatives can use the top bound only once. The fixed ambient coefficients have bounded derivatives to the required orders.

Where the partition is full write the difference as $\sum_\nu\psi_\nu(I-S_{t_\nu})h_d$. For each differentiated term use Taylor subtraction in $x$ through degree $K_*-1$. For positive derivatives in the logarithmic scale the kernel annihilates even the constant term, and all other required moments vanish too. The preceding estimate holds on the convolution segments in $\mathcal U_j$ and $J_j$ varies there by $O(1)$. The result is bounded by
\[
 \cP_k M\exp\big(-K_*\lambda(1-\tau)J_j\big).
\]
Since $K_*\lambda(1-\tau)>4$, this proves \eqref{eq:old}. At each fixed joint order the number of additional spatial derivatives used is finite and independent of the step.
\end{proof}

\subsection{The two commutators}

\begin{lemma}\label[lemma]{lem:comm}
On $\mathcal U^+$,
\begin{equation}\label{eq:comm}
 |D(H_d\dot U_d)+\cS D u_d|_{[k]}
 \le\cP_k M \exp(-da A-\lambda J/2).
\end{equation}
\end{lemma}
\begin{proof}
Since $H_d V_d=-u_d$, the expression before taking norms is
\[
 D[H_d,\cS]V_d-[D,\cS]u_d.
\]
We detail the gain at one length $t=t_\nu$. Suppress the parameter and write $\kappa_t$ for the scaled kernel. For $Y=\sum y_l\partial_l$ acting on scalar coefficients, $[Y,S_t]u$ has kernel
\[
 \sum_l\big\{(y_l(x)-y_l(x'))\partial_l\kappa_t(x-x')
             +(\partial_l y_l)(x')\kappa_t(x-x')\big\}.
\]
Its integral norm is bounded by $C\|Y\|_{C^1}$ and it kills constants. Subtract $u(x)$ to gain $t^{1/2}$ by \eqref{eq:u}. Terms with $Y\psi_\nu$ can be summed after the same subtraction because the partition is full.

For a real-linear matrix coefficient $H$, the integral of $[H,S_t]V$ uses
$(H(x)-H(x'))\kappa_t(x-x')$. After one output derivative its integral norm is bounded by $C\|H\|_{C^1}$. Subtracting $V(x)$ inside the differentiated integral again gains $t^{1/2}$. The action of the differentiated kernel on that constant is
$\nabla_x(H-S_tH)(x)V(x)$, of size at most $Ct\|H\|_{C^2}|V(x)|$. The term without an output derivative gains $t$ directly. The reality of $\kappa$ allows the same computation on real and imaginary components.

For joint derivatives, first commute spatial derivatives through the individual convolutions and apply the product rule. One obtains the same commutators with differentiated coefficients and data, including commutators with logarithmic scale derivatives of the kernel when parameters differentiate $t_\nu$. Their integral norms and first absolute moments have the same bounds as before. The logarithmic derivatives have zero integral, so their action on a constant in the second commutator uses $\nabla H(x')-\nabla H(x)$. Terms involving derivatives of the partition still allow constant subtraction by differentiating its sum, or by zero mass. Only polynomial factors arise outside these estimates. At most three extra spatial derivatives of $U$ are used, including the derivative in $H_2$ or $Y$. Using \eqref{eq:u} and $t_\nu^{1/2}\le C e^{-\lambda J/2}$ finishes the proof.
\end{proof}

\subsection{Closing the estimates}

For $d=1,2$ we claim on $\mathcal U^+$ that
\begin{equation}\label{eq:nonlin}
 |h_d^+-h_d-D(H_d\dot U_d)|_{[k]}
 \le\cP_k M e^{-(d+1/2)A}.
\end{equation}
First consider the linear terms. The variation of $c$ with respect to the slice variables costs at most one spatial derivative of their increments, hence at most $\cP_k M e^{-(2a-0.066)A}$ by \eqref{eq:inc}. Its frame commutator in \cref{lem:linear} has the additional factor $e^{-A}$. For the slice equation we need the bound
\[
 |\nabla_x f|_{[k]}\le\cP_k M e^{-A}.
\]
Take a first difference of a joint derivative of $f$ at length $e^{-A}$. The segment is in $\mathcal U$ by \eqref{eq:nest}, and $A$ varies by $O(Le^{-A})$ there. The value bound is $M e^{-2A}$ up to a constant and two extra spatial derivatives cost at most $\cP_k M$ by \eqref{eq:errors}. This proves the bound. Therefore in \eqref{eq:variation} the terms after $Y_i(Bh)$ cost at most $\cP_k M e^{-(2a+1)A}$. The frame variation in $f$ costs $\cP_k M e^{-(a+2)A}$.

For the Taylor remainders the frame and slice increments through one extra derivative have respective exponents $a-0.066$ and $2a-0.066$ in units of $A$. The remainder for $c$ is at least quadratic. For $f$ each product in the second-order remainder contains at least one slice increment, since $f$ is linear in $B$ for fixed $(W,F)$. Thus the exponents are at least $2a-0.132$ and $3a-0.132$, respectively. Differentiating the integral Taylor formula uses smooth coefficients on a fixed compact set of first jets and at most one top joint norm. This gives \eqref{eq:nonlin}.

Now $D u_d=h_d-r_d$ throughout the convolution regions at points of $\mathcal U^+$. Combining \eqref{eq:r}, \eqref{eq:old}, \eqref{eq:comm} and \eqref{eq:nonlin} gives
\begin{align}
 |h_d^+|_{[k]}\le\cP_k M\big(&e^{-4J}
    +e^{-dbA+1.1d\eps Ls}\notag\\
    &+e^{-daA-\lambda J/2}+e^{-(d+1/2)A}\big).\label{eq:next}
\end{align}
For the convolved remainder only the supremum of each joint derivative is needed, since derivatives on the lengths give kernels of bounded integral norm times polynomial factors. As $d(b-a)\le6\eps<\lambda/2$ and $J\ge A$, \eqref{eq:nest} gives
\begin{equation}\label{eq:gain}
 e^{dA^+}|h_d^+|_{[k]}\le\cP_k M e^{-3\eps Ls}.
\end{equation}

\begin{proof}[Proof of \cref{thm:slice}]
For $k=1$ choose $L_0$ large enough that \eqref{eq:gain} gives the error bound of \eqref{eq:low} at every next step and the series of low displacements in \cref{lem:inc} has sum less than $\eta_*$. All constants used for this choice are uniform under small initial dilation, requiring ambient derivatives only through a fixed finite order, for example $K_*+20$. Dilate to ensure the initial bounds. This proves \eqref{eq:low} inductively. Each individual step is smooth by \cref{lem:jets}.

For $k\ge2$ assume the bounds through order $k-1$. At large $j$ the right side of \eqref{eq:gain} is at most $M_{j,k}/2$. By \eqref{eq:inc}, the other contribution to the maximum in \eqref{eq:highnorm} increases by at most $\cP_k e^{-0.60Ls}M_{j,k}$. Consequently
\[
 M_{j+1,k}\le (1+\cP_k e^{-0.60Ls}) M_{j,k}
\]
eventually. This product converges, and the finite initial segment has finite norms. Induction and \eqref{eq:inc} now give joint smooth convergence on the fixed box, with no further choice of dilation or shrinking of the parameter ball.

A common product neighborhood lies in all $\mathcal U_j$ by the bound on $R_\infty$ and the small displacement from \eqref{eq:f0}. The limiting $G$ is arbitrarily close to the identity in $C^1$, so on this product it is a diffeomorphism onto a set containing the initial point, taking the displacement small relative to the radii. By \eqref{eq:low} and invertibility of $B$, the limiting fields satisfy $G_*Y_i\in E$. The induced CR dimension is exactly two since a complex subspace disjoint from its conjugate in the complexification of a real five-space has dimension at most two. Strict convexity and coorientation follow by the fixed low-order closeness. This proves the theorem.
\end{proof}

\section{Local frames}\label{sec:frames}

\begin{proof}[Proof of \cref{thm:frame}]
For $n=3$, \cref{thm:slice} realizes the given manifold as a strictly convex graph. By a change of tangent coordinates and rescaling as in Section~\ref{sec:slice} we may use a graph arbitrarily close to \eqref{eq:f0}. In detail, in holomorphic graph coordinates with tangent plane $\im Z_3=0$, normalize the Hermitian quadratic part in $Z'$ and change the last coordinate by subtracting a holomorphic quadratic in all coordinates to remove the pure harmonic and mixed terms of the height on the tangent plane. Here $Z_3$ is real on that plane. Pull back by $(Z',Z_3)\mapsto(\delta Z',\delta^2 Z_3)$ and use the convexifying last coordinate in \eqref{eq:f0}. The normalized antiholomorphic fields push forward to fields of size $O(\delta)$ with all fixed derivatives on the dilated chart. Thus the coefficients of the pulled-back connection form tend to zero in fixed smooth norms.

Keep this graph fixed. Start at $B=I_\ell$ and use only the frame equation $c=(DB+B\omega)B^{-1}$, for which $D c=c\wedge c$ by flatness. Equations \eqref{eq:two} and \eqref{eq:smoothing} with $d=1$ and $H_1\dot B=\dot B B^{-1}$ define the iteration. All estimates of Sections \ref{sec:weights}--\ref{sec:iteration} apply with the slice variations zero and with no curvature term. They use only the displayed compatibility equation, smooth first-jet dependence and the frame variation in \cref{lem:linear}. Hence $B$ converges smoothly to an invertible matrix with $c=0$ on the common patch, as required.
\end{proof}

\section{Filling the slices}\label{sec:fill}

By \cref{thm:slice} identify a neighborhood with a patch of
\[
 \Sigma=\{(Z,y)\in\C^3\times\C^{n-3}:
 \im Z_3=h(Z_1,Z_2,\re Z_3,y)\}
\]
by $(x,y)\mapsto(F(x,y),y)$. Transport the given CR structure to $\Sigma$. So far only the fixed-$y$ slices have their usual embedded CR structure. We fill the region $\cD$ above the graph using the ordinary complex coordinates in the $Z$ variables.

\begin{lemma}\label[lemma]{lem:fill}
Every smooth function on $\Sigma$ which is CR on each slice extends uniquely as a germ to $\cD\cup\Sigma$, smoothly in all variables and holomorphically in $Z$.
\end{lemma}
\begin{proof}
Use fixed unitary coordinates at the reference point with first coordinate $\xi$ along a complex tangent direction of the central slice and last imaginary axis the inward normal. In these coordinates we still have a strictly convex graph on each nearby slice. For fixed $\gamma=(Z_2,Z_3,y)$ near the reference parameter consider the sections
\[
 \Delta_\gamma=\{\xi:h(\xi,Z_2,\re Z_3,y)<\im Z_3\}.
\]
For levels above the minimum in $\xi$ by a sufficiently small amount these are convex discs with smooth boundary, relatively compact in the chart. The minimum point depends smoothly on the other variables by strict convexity. At the minimum the discs collapse to a point.

For a given function $u$ the moments
\[
 I_j(\gamma)=\int_{\partial\Delta_\gamma}u\,\xi^j\,\dd\xi,\qquad j\ge0 ,
\]
are holomorphic in $(Z_2,Z_3)$ on the parameter region of noncollapsed discs. Indeed $u\xi^j\,\dd\xi\wedge\dd Z_2\wedge\dd Z_3$ is closed on each fixed-$y$ graph, and integration along closed fibers commutes with exterior differentiation up to sign. The moments tend to zero at collapse by the length bound for convex curves of shrinking diameter. For fixed $Z_2,y$ extend them by zero across the minimum curve in the $Z_3$ plane. Morera's theorem gives holomorphy across this smooth curve, so they vanish. Consequently the exterior Cauchy integral is zero by expansion at infinity and connectedness of the exterior.

The interior Cauchy integral gives an extension to the discs. Holomorphy in $Z_2,Z_3$ follows by the same closed-form argument with factor $(\xi'-\xi)^{-1}$ on the integration curve, where $\xi$ is fixed inside. We detail regularity near the boundary. Away from collapse choose a smooth periodic parametrization $\xi'=\zeta(s,\gamma)$. Subtracting the value of the density at the nearest boundary point gives identical continuous inside and outside limits for the subtracted integral by domination in tubular coordinates. The constant density gives the jump, hence the interior trace is $u$. For a density $a$ in the parametrized Cauchy integral, differentiation in $\xi$ replaces $a$ by $a_s/\zeta_s$ by integration by parts. A real parameter derivative at fixed $\xi$ replaces it by
$a_\gamma-a_s\zeta_\gamma/\zeta_s$ for that parameter component. These formulas iterate and give continuous traces for all derivatives on noncollapsed circles.

On $\Sigma$ write, with real parameter components $y_\alpha$,
\[
 \dd u=\sum_{j=1}^3 u_j\,\dd Z_j+\sum_{\alpha=1}^{2n-6} v_\alpha\,\dd y_\alpha .
\]
These covectors form a basis of the annihilator of the slice CR fields. All coefficients are smooth and slice CR, by contracting $\dd^2 u=0$ with those fields. By the trace result and independence of the covectors these coefficients are the boundary values of the corresponding holomorphic and real parameter derivatives of the extension. Thus the interior derivatives equal the Cauchy extensions of these coefficients, by uniqueness on each disc. Repeat for all orders. At collapse every such extension tends continuously to the prescribed coefficient by the maximum principle applied after subtracting its limiting value. This gives smoothness up to the graph. The same discs give uniqueness since the construction fits inside any prescribed smaller patch.
\end{proof}

\begin{proof}[Proof of the local assertion of \cref{thm:side}]
Use complex notation $y_1,\ldots,y_{n-3}$ for the parameters. The projection of $E$ onto the complexified parameter space has kernel the two slice fields. Its image is a graph over the $\partial_{\bar y_a}$ directions, transverse to its conjugate, by closeness in $C^1$ to the model of Section~\ref{sec:slice}. Choose smooth lifts $L_a\in E$ with $L_a\bar y_b=\delta_{ab}$. Put
\[
 A_{ab}=L_a y_b,\qquad C_{aj}=L_a Z_j .
\]
These functions are independent of the lifts. For any slice field $Y$, $[Y,L_a]$ belongs to $E$ and kills all $\bar y_b$, so is a slice field. Hence $Y A_{ab}=Y C_{aj}=0$. Likewise $[L_a,L_b]$ is a slice field.

Extend the coefficients by \cref{lem:fill}, writing tildes for the extensions. In $\cD\cup\Sigma$ take the span of the fields
\[
 \partial_{\bar Z_j},\qquad
 \mathcal L_a=\partial_{\bar y_a}
  +\sum_b\wt A_{ab}\partial_{y_b}
  +\sum_j\wt C_{aj}\partial_{Z_j}.
\]
The parameter graph remains transverse to its conjugate on shrinking, so this defines an almost complex structure. At the boundary it contains $E$ because $L_a-\mathcal L_a$ involves only $\partial_{\bar Z_j}$. Some $\partial_{\bar Z_j}$ is transverse to the boundary, so the induced structure equals $E$ by rank.

The brackets with $\partial_{\bar Z_j}$ vanish by holomorphy. Each coefficient of $[\mathcal L_a,\mathcal L_b]$ is holomorphic in $Z$ since parameter derivatives at fixed $Z$ preserve holomorphy. Its trace vanishes: acting on an extended coefficient at the edge, $\mathcal L_a$ agrees with $L_a$ acting on its trace. Thus the traces of the bracket coefficients are $[L_a,L_b]$ applied to $y_c,Z_j$. Uniqueness in \cref{lem:fill} proves that the bracket is zero. The structure is integrable up to the edge. The boundary conormal restricts to the positive one on the convex slices and hence has the prescribed sign on $M$.
\end{proof}

\section{Collars and embeddings}\label{sec:collar}

We explain the passage from local to global in some detail. The comparison theorem we use gives a map identifying two extensions. The following construction does not require that such maps be chosen compatibly on triple overlaps.

\begin{proof}[Proof of the global assertion of \cref{thm:side}]
Use smooth product collars with signed coordinate $t\le0$. With the holomorphic bundle $\bar E$ in the convention of Catlin and $\theta(X_0)=1$, the choice of side gives $\dd t(JX_0)<0$ at the edge. The local assertion supplies collar germs at all points. We use \cite[Theorem 1.4]{Ca}: two same-side smooth integrable extensions of the same CR structure with at least two positive Levi eigenvalues are biholomorphically equivalent by a boundary-fixing map on thin collars over a relatively compact smoothly bounded subdomain. One can restrict both original collars to a common constant width over a slightly larger open set and rescale before applying the theorem.

Suppose we have two collar structures $J_U,J_V$ near the edge over open sets $U,V$ and wish to combine them near compact subsets $K\subset U$, $L\subset V$. Choose precompact neighborhoods $A,B$ of the respective compact sets with closures in $U,V$. Enclose $\bar A\cap\bar B$ in a smoothly bounded relatively compact open subset of $U\cap V$ by a regular level of a bump function. By the comparison theorem, applied on the finitely many components, there is a boundary-fixing biholomorphism $\Phi$ from the first structure to the second as a germ along $\bar A\cap\bar B$. For empty intersection no identification is needed.

Use a cutoff $\chi$ equal to one near this compact intersection and supported in the open overlap where the germ is defined. With a product Riemannian exponential map put
\[
 \Psi(p)=\exp_p\big(\chi(x)\exp_p^{-1}\Phi(p)\big),
 \qquad p=(x,t),
\]
and take $\Psi$ to be the identity elsewhere. This is defined over $\bar B$ for small width. At the edge its differential is the identity on the boundary tangent and acts on the normal quotient by
$1-\chi+\chi\,\partial_t\Phi_t>0$.
It is therefore a local diffeomorphism into the second collar after shrinking. Use $J_U$ on $A$ and $\Psi^*J_V$ on $B$. They agree over the overlap for a common small width by compactness. This gives an integrable extension preserving the original germ near $K$.

For a compact exhaustion $K_j\subset\operatorname{int}K_{j+1}$ cover each next compact by finitely many compact subsets of local extension patches. Attach these successively, adding each compact to the core. This gives a stabilized germ near every $K_j$. To obtain a single representative, take a locally finite precompact refinement of the interiors, with closures in the respective interiors, and take the corresponding representatives. Near each edge point only finitely many closures occur and the representatives agree for some positive width locally, since the later ones preserved the earlier germs. Choose a smooth positive function $g$ subordinate to these widths, for example a partition-of-unity average of admissible local constant widths. At each point the largest participating width is admissible there. The structures therefore glue on $-g(x)<t\le0$, as claimed.
\end{proof}

\begin{proof}[Proof of \cref{thm:embed}]
In the semipositive case the side constructed in \cref{thm:side} is weakly pseudoconvex near the point. Catlin's boundary Newlander--Nirenberg theorem \cite{CaNN}, in the local form stated also in \cite[p.~468]{Ca}, gives holomorphic coordinates smooth up to this boundary. Restrict them to the edge.

In the mixed case apply \cref{thm:side} for each conormal sign. Put the collars on opposite sides of the same signed coordinate. Reversal of both the conormal and the collar parameter gives agreeing complex normal orientations. We use the jet matching of \cite[Theorem 4.2 and the proof of Theorem 1.3, p.~536]{Ca}. Extend the two smooth structures across the edge as almost complex structures, using local graph coordinates for the space of almost complex structures. Both are integrable to infinite order there and induce the same CR bundle. The cited theorem identifies their infinite jets by a diffeomorphism fixing the edge. It preserves the two halves by the normal orientation. The matched structures give a smooth integrable structure across the edge. Ordinary Newlander--Nirenberg gives the local coordinates.

For a global coorientation the same matching works on the two global collars. In detail, smooth extensions across the edge can be made in the vector bundle of graphs over the boundary values using a product identification, local smooth extension of sections and a partition of unity. Shrink to a variable width to keep the graphs transverse to their conjugates and rescale both halves by one common smooth function of the base point before applying the matching theorem. The resulting complex manifold contains $M$ as its zero section.
\end{proof}

\section{The Levi form in Rossi's Example 3}\label{sec:rossi}

We check the example because a nonrealizable hypersurface with two eigenvalues of each sign, even in the presence of a null direction, would contradict \cref{thm:embed}. The relevant construction in \cite{Ro} is the eleven-dimensional lift of the punctured cone on pp.~472--474, distinct from the twistor manifold of Theorem 4.9 of that paper. We give the full sign count. Throughout this section inertia lists the positive, negative and zero indices in that order.

\begin{proposition}\label[proposition]{prop:rossi}
Wherever the construction of \cite[\S5, Example 3]{Ro} gives a CR hypersurface, its Levi inertia is $(1,1,3)$.
\end{proposition}
\begin{proof}
Use the notation on p.~473 of \cite{Ro}. On $\widehat N\times\R_{x_0}$ the new field is
\[
 \bar W=u\partial_{x_0}+\partial_{x_j},\qquad j\in\{3,4\}.
\]
Both choices of $u$ have $u(y^0)=\ii$. Wherever this gives a CR hypersurface, $\im u\ne0$, since otherwise $\bar W$ would be a nonzero real vector in the CR bundle. Let $\eta$ be a nonzero real covector annihilating the new complex tangents and write $\eta_l=\eta(\partial_{x_l})$ for $l=0,j$. Then
\[
 u\eta_0+\eta_j=0,\qquad \im u\ne0,
 \qquad\text{so}\qquad \eta_0=\eta_j=0.
\]
Indeed the span of $\bar W,W$ contains both real coordinate directions. This contradicts the assertion about the components of $\eta$ preceding the bracket computation on p.~473. For each vertical field $Y$ of \cite[(5.5)]{Ro} we have
\[
 \eta([Y,\bar W])=(Yu)\eta_0=0 .
\]
In particular the column denoted by $w$ on p.~473 vanishes.

To see that the whole new line is in the Levi kernel, recall that translation in $x_j$ preserves the old CR structure. For an old conjugate field $X$ extended independently of $x_0$, the bracket
\[
 [\bar W,X]=[\partial_{x_j},X]-(Xu)\partial_{x_0}
\]
pairs to zero with $\eta$. Also $[\bar W,W]$ is a multiple of $\partial_{x_0}$. This argument applies to the lift by any infinitesimal real CR symmetry in \cite[Proposition 5.4]{Ro}.

It remains to compute the old block for the restricted conormal. This is the cone calculation in Rossi's proof of \cite[Proposition 3.8, pp.~462--463]{Ro}. We recall it using only the vertical tangent and the horizontal projection in \cite[(3.12)--(3.14)]{Ro}, so no formula for the vertical part of $\bar Z$ is needed.

Put $G=\operatorname{diag}(1,1,1,g)$ as in the equation of the cone in Example 3, with $g>0$. Thus $y^{\mathsf t}Gy=0$, $y\ne0$. The vertical holomorphic tangent consists of $Y=\sum a_l\partial_{y_l}$ with $y^{\mathsf t}Ga=0$. The vertical fields and their conjugates span the complexified fiber tangent, so $\eta$ is represented by a nonzero real column $c$ in the four base coordinates, since $\eta_0=0$. The horizontal projection of $\bar Z$ is $Gy$, as also displayed in \cite[(5.7)]{Ro}. Consequently
\[
 \eta([Y,\bar Z])=c^{\mathsf t}Ga .
\]
Vanishing for every such $a$ would imply $c=\lambda y$, impossible since $c^{\mathsf t}Gc>0$. The vertical-vertical block vanishes because the fibers are complex submanifolds. Hence in the splitting into three vertical directions, the $Z$ direction and the $W$ direction the Levi matrix has the form
\[
 \begin{pmatrix}
 0_{3\times3}&v&0\\
 v^*&b&0\\
 0&0&0
 \end{pmatrix},\qquad v\ne0,\quad b\in\R .
\]
The two-dimensional block on the span of $v$ and the $Z$ direction has determinant $-\|v\|^2$. This proves the proposition.
\end{proof}

Thus the two references in the last paragraph of \cite[\S2]{BHN} do not supply a nonrealizable $2$-concave hypersurface. The other reference, \cite[condition (0.6)]{JT2}, concerns the case of a single eigenvalue of one sign. The distinction matters for the extension problem because obtaining opposite collars by the same theorem requires the sign condition for both choices of conormal.

\end{document}